\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalize,nameinlink]{cleveref}

\setlist{itemsep=2pt,topsep=4pt}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\GHD}{\mathrm{GHD}}
\newcommand{\sph}{\mathbb{S}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\VC}{VC}
\DeclareMathOperator{\LD}{LD}
\DeclareMathOperator{\Bin}{Bin}
\newcommand{\eps}{\varepsilon}

\title{\vspace{-1.5cm}\bfseries Disambiguations of Gap Hamming have large VC-dimension}
\author{Romain Bourneuf\thanks{Univ. Bordeaux, CNRS, Bordeaux INP, LaBRI, UMR 5800,
  F-33400 Talence, France.\newline\href{mailto:romain.bourneuf@ens-lyon.fr}{\texttt{romain.bourneuf@ens-lyon.fr}}}
  \and Antonin Kiladjian\thanks{Univ. Lyon, ENS de Lyon, UCBL, CNRS, LIP, France.
  \href{mailto:antonin.kiladjian@ens-lyon.fr}{\texttt{antonin.kiladjian@ens-lyon.fr}}}
  \and Stéphan Thomassé\thanks{Univ. Lyon, ENS de Lyon, UCBL, CNRS, LIP, France.
  \href{mailto:stephan.thomasse@ens-lyon.fr}{\texttt{stephan.thomasse@ens-lyon.fr}}}}
\date{}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
\noindent
A partial concept class labels each point by $0$, $1$ or $\star$ (undefined),
and a disambiguation replaces every $\star$ by a bit. We study the Gap Hamming
class on $\{-1,1\}^m$: the concept indexed by $x$ labels $y$ by $0$ if $x$ and
$y$ differ in at most $r$ coordinates, and by $1$ if they differ in at least
$m-r$ coordinates. We prove that every disambiguation of this class has
VC-dimension at least $c\,(\log m/\log(m/r))^2$, and that it is linear in $m$
when $m-2r=O(\sqrt m)$. For $r=\lfloor m/10\rfloor$ the class has Littlestone
dimension one. This gives a partial class on $N$ points of Littlestone
dimension one all of whose disambiguations have VC-dimension
$\Omega((\log\log N)^2)$, a quantitative form of a recent theorem of Bourneuf,
Kiladjian and Thomassé, and improves the $\Omega(\log\log N)$ separation of
Cheung, Hatami, Hatami and Hosseini for Littlestone dimension two. We also show
that for every fixed margin, in dimension $\exp(O(\sqrt k))$ every
disambiguation of the class of partial halfspaces with that margin on the
sphere contains every $k\times k$ binary pattern. The proof follows the
probability that a noisy copy of a random point lies in the concept indexed by
that point. It combines hypercontractivity of the noise operator, a chaining
argument over a family of bounded VC-dimension, and random restrictions.
\end{abstract}

\begin{center}
\fbox{\parbox{0.94\textwidth}{\small\raggedright\textbf{Note.} The proof in this paper was found by ChatGPT Astra 6.3, and the paper was written by Claude. We have not yet proofread any part of it. We are organising a collaboration to understand these results, to try to extend them and to produce a high-quality, human-written exposition. Researchers who are interested are invited to contact us by email at \href{mailto:romain.bourneuf@ens-lyon.fr}{\texttt{romain.bourneuf@ens-lyon.fr}}, \href{mailto:antonin.kiladjian@ens-lyon.fr}{\texttt{antonin.kiladjian@ens-lyon.fr}} or \href{mailto:stephan.thomasse@ens-lyon.fr}{\texttt{stephan.thomasse@ens-lyon.fr}}.}}
\end{center}

% ===========================================================================
\section{Introduction}\label{sec:intro}

In many learning problems one only needs to predict labels of points with a
special property, for instance points that are far from a decision boundary.
Alon, Hanneke, Holzman and Moran~\cite{AHHM} introduced \emph{partial concept
classes} to model this: a partial concept is a function from the domain to
$\{0,1,\star\}$, where $\star$ means ``undefined''. A natural way to learn a
partial class is to \emph{disambiguate} it, that is, to extend every partial
concept to a total one and learn the resulting total class. This raises the
question of whether a partial class of small combinatorial dimension always has
a disambiguation of small dimension.

The answer is negative. Alon et al.~\cite{AHHM} constructed, on an infinite
domain, a partial class of VC-dimension one with no disambiguation of finite
VC-dimension. Cheung, Hatami, Hatami and Hosseini~\cite{CHHH} gave, for every
$N$, a partial class on $N$ points of Littlestone dimension at most two all of
whose disambiguations have VC-dimension $\Omega(\log\log N)$, and asked whether
Littlestone dimension one already allows such a separation. Bourneuf,
Kiladjian and Thomassé~\cite{BKT} answered this affirmatively. One of their
examples is the Gap Hamming class, for which they showed, by a Ramsey-theoretic
argument, that the VC-dimension of every disambiguation tends to infinity. Their
argument gives no explicit bound. In this paper we prove an explicit bound with
a short analytic proof.

\paragraph{Partial matrices.}
We describe partial classes as matrices: rows are concepts and columns are
points. A \emph{partial matrix} $P$ on $X\times Y$ has entries in $\{0,1,\star\}$,
and a \emph{disambiguation} (or \emph{completion}) of $P$ is a binary matrix on
$X\times Y$ that agrees with $P$ on every entry different from $\star$. A set
$S\subseteq Y$ is \emph{shattered} by $P$ if for every $w\colon S\to\{0,1\}$
some row $x$ satisfies $P(x,s)=w(s)$ for all $s\in S$ (so a row with a $\star$ in
$S$ witnesses no pattern on $S$), and $\VC(P)$ is the largest size of a
shattered set. For a binary matrix this is the VC-dimension~\cite{VC71} of the
family of row supports. Clearly $\VC(A)\ge\VC(P)$ for every completion $A$ of
$P$.

For $x,y\in Q_m=\{-1,1\}^m$ let $\dist(x,y)$ be the number of coordinates in
which they differ. For an integer $0\le r<m/2$, the \emph{Gap Hamming matrix}
$\GHD^m_r$ is the partial matrix on $Q_m\times Q_m$ given by
\[
  \GHD^m_r(x,y)=
  \begin{cases}
    0 & \text{if } \dist(x,y)\le r,\\
    1 & \text{if } \dist(x,y)\ge m-r,\\
    \star & \text{otherwise.}
  \end{cases}
\]
Since $\dist(-x,y)=m-\dist(x,y)$, a completion amounts to choosing, for each
$x$, a set $F_x\subseteq Q_m$ that contains the ball of radius $r$ around $-x$ and
avoids the ball of radius $r$ around $x$. For $r=0$ two such sets suffice (the
half-cubes $\{y:y_1=-x_1\}$), but already for $r=\lfloor m/10\rfloor$, when both
balls are exponentially small, the family $\{F_x\}$ must be complex.

\subsection{Our results}

Logarithms are natural.

\begin{theorem}\label{thm:main}
There is an absolute constant $c>0$ such that for all integers $1\le r<m/2$,
every completion $A$ of $\GHD^m_r$ satisfies
\[
  \VC(A)\ \ge\ c\left(\frac{\log m}{\log(m/r)}\right)^{2}.
\]
Moreover, for every $B>0$ there is $c_B>0$ such that $\VC(A)\ge c_B\,m$ whenever
$m-2r\le B\sqrt m$.
\end{theorem}

Both parts follow from a single bound, \cref{thm:general}, which also covers
intermediate regimes: for instance, if $m-2r$ is of order $m^{3/4}$, then
$\VC(A)=\Omega(\sqrt m\,(\log m)^2)$. On the other side, a matrix with $2^m$ rows
has VC-dimension at most $m$, so the second part is tight up to the constant.
Moreover, $\GHD^m_r$ always has a completion of VC-dimension at most $2r+1$: fix
$2r+1$ coordinates and let $A(x,y)=1$ if $x$ and $y$ disagree on a majority of
them. For $r=\lfloor\alpha m\rfloor$ with $\alpha$ fixed, the minimum VC-dimension
of a completion is therefore between $\Omega((\log m)^2)$ and $O(m)$.

Frick, Hosseini and Vasileuski~\cite[Conjecture~39]{FHV} conjectured that the
minimum VC-dimension of a completion of $\GHD^m_r$ tends to infinity with $r$,
uniformly in $m$. \Cref{thm:main} confirms this along every sequence with
$\log(m/r)=o(\log m)$, but says nothing when $r\le m^{1-\eps}$.

\paragraph{Littlestone dimension one.}
The \emph{Littlestone dimension} $\LD(P)$~\cite{Lit88,CHHH} is the largest depth
of a complete binary tree whose internal nodes are labelled by columns, with the
two edges below each node labelled $0$ and $1$, such that every root-to-leaf path
is \emph{followed} by some row $x$: at each internal node $y$ on the path,
$P(x,y)$ is specified and equals the label of the edge taken. Labelling each
level by a single column shows that $\VC(P)\le\LD(P)$.

\begin{proposition}\label{prop:LD}
If $4r<m$, then $\VC(\GHD^m_r)=\LD(\GHD^m_r)=1$.
\end{proposition}

With $r=\lfloor m/10\rfloor$ and some padding by columns of stars, we obtain the
following quantitative separation.

\begin{corollary}\label{cor:LD}
There is $c'>0$ such that for every $N\ge2^{10}$ there is a partial matrix with $N$
columns and Littlestone dimension one, every completion of which has
VC-dimension at least $c'(\log\log N)^2$.
\end{corollary}

This improves on the separation of~\cite{CHHH} in two respects: the Littlestone
dimension drops from two to one, and the VC lower bound increases from
$\Omega(\log\log N)$ to $\Omega((\log\log N)^2)$. Since $\VC\le\LD$,
\cref{thm:main} also shows that every completion of
$\GHD^m_{\lfloor\alpha m\rfloor}$ has Littlestone dimension
$\Omega_\alpha((\log m)^2)$; Blondal, Hatami, Hatami, Lalov and
Tretiak~\cite{BHHLT} had shown $\Omega(\sqrt{\log m})$.

\paragraph{Halfspaces with a margin.}
Let $\sph^{m-1}\subseteq\R^m$ be the unit sphere and fix $\gamma\in(0,1)$. The
partial matrix $M^m_\gamma$ on $\sph^{m-1}\times\sph^{m-1}$ has
$M^m_\gamma(u,v)=0$ if $\langle u,v\rangle\ge\gamma$, $M^m_\gamma(u,v)=1$ if
$\langle u,v\rangle\le-\gamma$, and $\star$ otherwise. Each row is a partial
homogeneous halfspace with margin $\gamma$. Alon et al.~\cite{AHHM} asked whether
such classes can be disambiguated with bounded VC-dimension, and Bourneuf,
Kiladjian and Thomassé~\cite{BKT} showed that they cannot. Restricting to a
scaled copy of the cube, we obtain explicit bounds.

\begin{theorem}\label{thm:sphere}
$\VC(M^m_\gamma)\le\gamma^{-2}$. If $m\ge4/(1-\gamma)$, every completion $A$ of
$M^m_\gamma$ satisfies $\VC(A)\ge c\,\bigl(\log m/\log\frac{4}{1-\gamma}\bigr)^2$,
already when restricted to $\{\pm1/\sqrt m\}^m$ on both sides.
\end{theorem}

\begin{corollary}\label{cor:ramsey}
For every $\gamma\in(0,1)$ there is $C_\gamma$ such that if
$m\ge\exp(C_\gamma\sqrt k)$, every completion of $M^m_\gamma$ contains every
binary $k\times k$ matrix as a submatrix (with distinct rows and distinct
columns). The same $k$ columns work for all $k\times k$ matrices.
\end{corollary}

\subsection{Related work}

Several recent papers study other complexity measures of completions of Gap
Hamming. Frick, Hosseini and Vasileuski~\cite{FHV} determined the sign-rank of
$\GHD^m_r$ up to lower-order terms. Blondal et al.~\cite{BHHLT} proved the
Littlestone dimension bound mentioned above and deduced that every completion
has unbounded randomized communication complexity. Hosseini~\cite{Hos} proved
exponential lower bounds on the trace norm and the factorization norm of
completions, and an $\Omega((\log m)^2)$ bound on the randomized communication
complexity of Boolean completions, for the thresholds $m/4$ and $3m/4$. Dahiya,
Göös, Harms, Hatami, Hatami, Lovett and Yuan~\cite{DGHHHLY} proved an
$\Omega(m^{2/3})$ bound on randomized communication complexity for the
thresholds $m/3$ and $2m/3$, and Chen, Chakraborty, Pavan and
Vinodchandran~\cite{CCPV} an $\Omega(m)$ bound on randomized one-way
communication complexity for a fixed linear gap. None of these measures bounds
the VC-dimension from below. For example, the greater-than matrix on $[N]$ has
VC-dimension one, while its Littlestone dimension and randomized communication
complexity are unbounded.

\subsection{Proof overview}\label{sec:overview}

Let $A$ be a completion of $\GHD^m_r$ with VC-dimension $d$ and rows
$F_x=\{y:A(x,y)=1\}$. Replacing $A(x,y)$ by $1-A(x,-y)$ if necessary, we may
assume that at least half of the entries of $A$ are ones.

\paragraph{Interpolating in the noise.}
For $t\in(0,1]$, let $X$ be uniform in $Q_m$ and obtain $Y$ by flipping each
coordinate of $X$ independently with probability $t/2$, and put
$p_t=\Prob[Y\in F_X]$. At $t=1$ the strings are independent, so $p_1\ge1/2$. At
$t=r/m$ the expected distance between $X$ and $Y$ is $r/2$, and $F_X$ avoids the
ball of radius $r$ around $X$, so $p_{r/m}\le e^{-\Omega(r)}$. The core of the
proof is that bounded VC-dimension prevents $p_t$ from decaying quickly as $t$
decreases:
\begin{equation}\label{eq:step-overview}
  \log\frac{K}{p_t}\ \le\ 8\,\log\frac{K}{p_{(1+h)t}},\qquad
  h=\frac1{2\sqrt d},
\end{equation}
for an absolute constant $K$. Iterating~\eqref{eq:step-overview} about
$2\sqrt d\log(m/r)$ times, from $t=1$ down to $t=r/m$ (\cref{fig:steps}), gives
$\log(1/p_{r/m})\le(m/r)^{O(\sqrt d)}$, and comparing this with
$p_{r/m}\le e^{-\Omega(r)}$ yields \cref{thm:main}.

\paragraph{The key estimate.}
At $t=1$, inequality~\eqref{eq:step-overview} compares independent strings with
$(-h)$-correlated ones. If $F_x=F$ did not depend on $x$, then $\Prob[Y\in F]$
would equal $\mu(F)$ for every correlation, since $Y$ is always uniform. The
difficulty is that $F_X$ is chosen after seeing $X$. Our main lemma
(\cref{lem:chaining}) shows that this choice helps little: if $\cF$ is a family
of VC-dimension at most $d$ whose members have measure at most $a$, and $(X,Y)$
is $\rho$-correlated with $|\rho|\le1/(2\sqrt d)$, then
$\Prob[Y\in F_X]\le Ca^{1/4}$ for every rule $x\mapsto F_x\in\cF$. For a finite
family of $M$ sets, hypercontractivity~\cite{Bon70,Bec75} and Hölder's inequality
give $\Prob[Y\in F_X]\le M^{1/q}a^{1/2}$ whenever $|\rho|\le1/\sqrt{q-1}$
(\cref{lem:list}). Up to an error $\delta$, a family of VC-dimension $d$ has at
most $(C/\delta)^d$ members~\cite{Hau95}. With $q=4d$ the factor $M^{1/q}$ is
then only $(C/\delta)^{1/4}$, and chaining over the scales
$\delta=a,a/2,a/4,\dots$ sums these contributions to $O(a^{1/4})$. The
correlation scale $1/\sqrt d$ cannot be improved here (\cref{rem:sharp}), and it
becomes the step size $h$ in~\eqref{eq:step-overview}.

\paragraph{Random restrictions.}
Applying the key estimate to the light rows of $A$ gives~\eqref{eq:step-overview}
at $t=1$ (\cref{lem:step0}). For general $t$, note that a pair with noise rate
$t$ is obtained by fixing each coordinate with probability $1-t$ (with equal
values in $X$ and $Y$) and drawing the remaining coordinates independently.
Drawing them $(-h)$-correlated instead gives noise rate $(1+h)t$. So the case
$t=1$, applied on random subcubes and averaged with Jensen's inequality,
gives~\eqref{eq:step-overview} for every $t$ (\cref{lem:restriction}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth]
  \draw[->] (0,0) -- (12.4,0) node[right] {$\log t$};
  \foreach \i in {0,...,9} { \draw ({1+1.15*\i},0.12) -- ({1+1.15*\i},-0.12); }
  \node[below] at (1,-0.2) {$t=r/m$};
  \node[below] at ({1+1.15*9},-0.2) {$t=1$};
  \node[above,align=center] at ({1+1.15*9},0.25)
     {$p_1\ge\tfrac12$\\[-1pt]\footnotesize independent};
  \node[above,align=center] at (1,0.25)
     {$p_{r/m}\le e^{-\Omega(r)}$\\[-1pt]\footnotesize distance $\approx r/2$};
  \draw[decorate,decoration={brace,amplitude=4pt,mirror}]
     ({1+1.15*6},-0.75) -- ({1+1.15*7},-0.75)
     node[midway,below=5pt] {\footnotesize $t\mapsto(1+h)t$};
  \draw[->,thick] ({1+1.15*8.6},1.75) -- ({1+1.15*0.4},1.75)
     node[midway,above]
     {\footnotesize each step multiplies $\log(K/p_t)$ by at most $8$;
      about $2\sqrt d\log(m/r)$ steps};
\end{tikzpicture}
\caption{The noise rate is decreased from $1$ to $r/m$ in multiplicative steps
of size $1+h$, with $h=1/(2\sqrt d)$.}
\label{fig:steps}
\end{figure}

\paragraph{Organization.}
\Cref{sec:prelim} sets up notation and recalls the two results we use.
\Cref{sec:key} proves the key estimate, \cref{sec:noise} propagates it across
noise levels, and \cref{sec:main} proves \cref{thm:main}. \Cref{sec:LD} proves the
results on Littlestone dimension and halfspaces, and \cref{sec:open} lists open
problems.

% ===========================================================================
\section{Preliminaries}\label{sec:prelim}

We write $\mu$ for the uniform probability measure on $Q_m$ and
$\|f\|_q=(\E_\mu|f|^q)^{1/q}$. For a binary matrix $A$ on $Q_m\times Q_m$, its
rows are the sets $F_x=\{y:A(x,y)=1\}$, and $\VC(A)$ is the VC-dimension of
$\{F_x:x\in Q_m\}$. Deleting rows or columns does not increase the
VC-dimension.

\paragraph{Noise.}
For $\rho\in[-1,1]$, a \emph{$\rho$-correlated pair} $(X,Y)$ consists of a
uniform $X\in Q_m$ and a string $Y$ with, independently for each $i$, $Y_i=X_i$
with probability $(1+\rho)/2$ and $Y_i=-X_i$ otherwise. Then $Y$ is uniform and
$\dist(X,Y)\sim\Bin(m,(1-\rho)/2)$. We also use the \emph{noise rate}
$t=1-\rho\in[0,2]$, and write $\Prob_t$ for the law of a $(1-t)$-correlated
pair, so that $\E_t\dist(X,Y)=tm/2$. For a binary matrix $A$ on $Q_m\times Q_m$,
\[
  p_t(A)=\Prob_t[A(X,Y)=1]=\Prob_t[Y\in F_X].
\]
Thus $p_1(A)$ is the proportion of ones in $A$. The \emph{noise operator} is
$T_\rho f(x)=\E[f(Y)\mid X=x]$ for a $\rho$-correlated pair $(X,Y)$. It is
linear and positive, and $T_\rho\1_E(x)=\Prob[Y\in E\mid X=x]$.

\begin{theorem}[Hypercontractivity~\cite{Bon70,Bec75}; see~\cite{OD14}]
\label{thm:hyper}
If $q\ge2$ and $|\rho|\le1/\sqrt{q-1}$, then $\|T_\rho f\|_q\le\|f\|_2$ for all
$f\colon Q_m\to\R$.
\end{theorem}

The theorem is usually stated for $\rho=1/\sqrt{q-1}$. Smaller $|\rho|$ follow
from $T_\rho=T_{1/\sqrt{q-1}}T_{\rho\sqrt{q-1}}$ and $\|T_\sigma g\|_2\le\|g\|_2$,
and negative $\rho$ from $T_{-\rho}f(x)=T_\rho f(-x)$.

\paragraph{Packing.}
A family $\cN$ of subsets of $Q_m$ is \emph{$\delta$-separated} if
$\mu(E\triangle F)>\delta$ for all distinct $E,F\in\cN$. A maximal
$\delta$-separated subfamily $\cN\subseteq\cF$ is a \emph{$\delta$-net} of $\cF$:
every $F\in\cF$ has some $E\in\cN$ with $\mu(E\triangle F)\le\delta$.

\begin{theorem}[Haussler~\cite{Hau95}]\label{thm:haussler}
Let $d\ge1$ and $0<\delta\le1$. A $\delta$-separated family of subsets of $Q_m$
of VC-dimension at most $d$ has at most $e(d+1)(2e/\delta)^d\le(C_0/\delta)^d$
members, where $C_0=4e^2$.
\end{theorem}

(The second inequality uses $e(d+1)\le(2e)^d$. Any bound of the form
$(C/\delta)^{O(d)}$, such as Dudley's~\cite{Dud78}, would suffice with worse
constants.)

% ===========================================================================
\section{Choosing a set after seeing \texorpdfstring{$X$}{X}}\label{sec:key}

Throughout this section, $(X,Y)$ is a $\rho$-correlated pair in $Q_m$. We bound
the probability that $Y$ lands in a small set chosen as a function of $X$, first
when the choice is among finitely many sets, and then when it is among the
members of a family of bounded VC-dimension.

\begin{lemma}\label{lem:list}
Let $q\ge2$ and $|\rho|\le1/\sqrt{q-1}$, and let $E_1,\dots,E_M\subseteq Q_m$
have measure at most $\eta$. Then
\[
  \E_X\Bigl[\max_{1\le i\le M}T_\rho\1_{E_i}(X)\Bigr]\ \le\ M^{1/q}\,\eta^{1/2}.
\]
\end{lemma}

\begin{proof}
Let $i(x)$ be an index attaining the maximum at $x$, and let $A_j=i^{-1}(j)$.
For each $j$, Hölder's inequality and \cref{thm:hyper} give
\[
  \E_\mu\bigl[\1_{A_j}T_\rho\1_{E_j}\bigr]\le\|\1_{A_j}\|_{q/(q-1)}\,
  \|T_\rho\1_{E_j}\|_q\le\mu(A_j)^{1-1/q}\,\eta^{1/2}.
\]
Summing over $j$ and using Hölder's inequality once more, together with
$\sum_j\mu(A_j)=1$, gives
$\E_X[\max_iT_\rho\1_{E_i}(X)]\le\eta^{1/2}\sum_j\mu(A_j)^{1-1/q}\le
\eta^{1/2}M^{1/q}$.
\end{proof}

Without the noise, the best bound would be $M\eta$, attained when $Y=X$ and the
$E_i$ are disjoint (if $M\eta\le1$). Hypercontractivity reduces the cost of the choice from $M$ to
$M^{1/q}$, which is what makes exponentially large families affordable.

\begin{lemma}[Key estimate]\label{lem:chaining}
Let $d\ge1$ and $0<a\le1$, and let $\cF$ be a nonempty family of subsets of $Q_m$
of VC-dimension at most $d$ with $\mu(F)\le a$ for every $F\in\cF$. If
$|\rho|\le1/(2\sqrt d)$, then
\[
  \E_X\Bigl[\max_{F\in\cF}T_\rho\1_F(X)\Bigr]\ \le\ C_1\,a^{1/4},\qquad
  C_1=\frac{\sqrt2\,C_0^{1/4}}{2^{1/4}-1}<18.
\]
In particular, $\Prob[Y\in F_X]\le C_1a^{1/4}$ for every map $x\mapsto F_x\in\cF$.
\end{lemma}

Applying \cref{lem:list} to a single $\delta$-net of $\cF$ does not suffice: if
$F$ is close to a net member $E$, the error term $T_\rho\1_{F\setminus E}$
again involves a small set chosen after seeing $X$. We therefore chain over all
scales, in the spirit of Dudley~\cite{Dud67} (\cref{fig:chain}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=0.9cm,>=Stealth,
  dot/.style={circle,fill=black!35,inner sep=1.3pt},
  hot/.style={circle,fill=black,inner sep=1.7pt}]
  \node at (0,3.0) {$\cN_0$};
  \node at (3,3.0) {$\cN_1$};
  \node at (6,3.0) {$\cN_2$};
  \node at (9,3.0) {$\cN_3=\cF$};
  \node[hot,label=left:{$\emptyset$}] (r) at (0,1.2) {};
  \foreach \y in {0.3,1.2,2.1} \node[dot] at (3,\y) {};
  \foreach \y in {-0.2,0.4,1.0,1.6} \node[dot] at (6,\y) {};
  \foreach \y in {-0.5,-0.1,0.3,0.7,1.1,1.5,1.9} \node[dot] at (9,\y) {};
  \draw[black!25] (0,1.2) -- (3,0.3);
  \draw[black!25] (0,1.2) -- (3,1.2);
  \draw[black!25] (3,0.3) -- (6,-0.2);
  \draw[black!25] (3,0.3) -- (6,0.4);
  \draw[black!25] (3,1.2) -- (6,1.0);
  \draw[black!25] (6,-0.2) -- (9,-0.5);
  \draw[black!25] (6,-0.2) -- (9,-0.1);
  \draw[black!25] (6,0.4) -- (9,0.3);
  \draw[black!25] (6,1.0) -- (9,0.7);
  \draw[black!25] (6,1.0) -- (9,1.1);
  \draw[black!25] (6,1.6) -- (9,1.5);
  \node[hot,label=above:{$E_1$}] (a) at (3,2.1) {};
  \node[hot,label={[label distance=-1pt]above right:{$E_2$}}] (b) at (6,1.6) {};
  \node[hot,label=right:{$F$}] (c) at (9,1.9) {};
  \draw[very thick] (r) -- (a);
  \draw[very thick] (a) -- (b);
  \draw[very thick] (b) -- (c);
  \node[fill=white,inner sep=1.5pt] at (1.5,2.2) {\footnotesize $B_{E_1}$};
  \node[fill=white,inner sep=1.5pt] at (4.5,2.3) {\footnotesize $B_{E_2}$};
  \node[fill=white,inner sep=1.5pt] at (7.5,2.25) {\footnotesize $B_{F}$};
\end{tikzpicture}
\caption{Nets $\cN_j$ at scales $\delta_j=2^{-j}a$, each member linked to its
parent. Every point of $F$ lies in at least one of the sets
$B_E=E\triangle\pi(E)$ along the chain from $\emptyset$ to $F$, and at level $j$
there are at most $|\cN_j|$ such sets, each of measure at most $2\delta_j$.}
\label{fig:chain}
\end{figure}

\begin{proof}[Proof of \cref{lem:chaining}]
Put $\delta_j=2^{-j}a$. Let $\cN_0=\{\emptyset\}$ and, for $j\ge1$, let
$\cN_j\subseteq\cF$ be a $\delta_j$-net of $\cF$ obtained as a maximal
$\delta_j$-separated subfamily, so that $|\cN_j|\le(C_0/\delta_j)^d$ by
\cref{thm:haussler}. Since distinct subsets of $Q_m$ satisfy
$\mu(E\triangle F)\ge2^{-m}$, we have $\cN_J=\cF$ for any $J$ with
$\delta_J<2^{-m}$.

For $j\ge1$ and $E\in\cN_j$, choose a parent $\pi(E)\in\cN_{j-1}$ with
$\mu(E\triangle\pi(E))\le\delta_{j-1}$. For $j=1$ we take $\pi(E)=\emptyset$, which
is allowed since $\mu(E)\le a=\delta_0$; for $j\ge2$ a parent exists because
$\cN_{j-1}$ is a $\delta_{j-1}$-net of $\cF\ni E$. Put $B_E=E\triangle\pi(E)$, so
that $\mu(B_E)\le2\delta_j$.

Given $F\in\cF=\cN_J$, let $E_J=F$ and $E_{j-1}=\pi(E_j)$, so that
$E_0=\emptyset$. For $y\in F$, the sequence $\1_{E_0}(y),\dots,\1_{E_J}(y)$ goes
from $0$ to $1$, so $y\in B_{E_j}$ for some $j$. Hence
$\1_F\le\sum_{j=1}^J\1_{B_{E_j}}$, and by positivity of $T_\rho$,
\[
  \max_{F\in\cF}T_\rho\1_F(x)\ \le\ \sum_{j=1}^{J}\,\max_{E\in\cN_j}T_\rho\1_{B_E}(x)
  \qquad\text{for all }x\in Q_m.
\]
We apply \cref{lem:list} at each level with $q=4d$, which is allowed since
$|\rho|\le1/(2\sqrt d)\le1/\sqrt{4d-1}$:
\[
  \E_X\Bigl[\max_{E\in\cN_j}T_\rho\1_{B_E}(X)\Bigr]
  \le|\cN_j|^{1/(4d)}(2\delta_j)^{1/2}
  \le\Bigl(\frac{C_0}{\delta_j}\Bigr)^{1/4}(2\delta_j)^{1/2}
  =\sqrt2\,C_0^{1/4}\,\delta_j^{1/4}.
\]
Summing over $j\ge1$ and using $\sum_{j\ge1}\delta_j^{1/4}=a^{1/4}/(2^{1/4}-1)$
concludes the proof; numerically $C_1\approx17.43$.
\end{proof}

\begin{remark}[The scale $1/\sqrt d$ is optimal]\label{rem:sharp}
Let $m=d$, $0<h\le1$, and $F_x=\{y:\dist(x,y)\ge d/2+hd/4\}$. The family
$\{F_x\}$ has at most $2^d$ members, so its VC-dimension is at most $d$, and
Chebyshev's inequality gives $\mu(F_x)\le4/(h^2d)$. But if $(X,Y)$ is
$(-h)$-correlated, then $\dist(X,Y)\sim\Bin(d,(1+h)/2)$, and Chebyshev's
inequality gives $\Prob[Y\in F_X]\ge1-4/(h^2d)$. So no bound of the form of
\cref{lem:chaining} holds for correlations $|\rho|\gg1/\sqrt d$.
\end{remark}

% ===========================================================================
\section{From independent strings to nearby strings}\label{sec:noise}

In this section, $A$ is a binary matrix on $Q_m\times Q_m$ with rows $F_x$, and
$d\ge1$ is an integer with $\VC(A)\le d$. We put
\[
  h_d=\frac{1}{2\sqrt d},\qquad K_0=1+C_1,\qquad K=K_0^{8/7}.
\]

\begin{lemma}[One step at independence]\label{lem:step0}
For $0\le h\le h_d$ we have $p_{1+h}(A)\le K_0\,p_1(A)^{1/8}$.
\end{lemma}

\begin{proof}
Let $p=p_1(A)=\E_X\mu(F_X)$. If $p=0$ all rows are empty and there is nothing to
prove, so assume $p>0$. \Cref{lem:chaining} needs small sets, so we treat the
heavy rows $H=\{x:\mu(F_x)>\sqrt p\}$ separately. By Markov's inequality
$\mu(H)\le\sqrt p$, and since $X$ is uniform under $\Prob_{1+h}$, these rows
contribute at most $\sqrt p$ to $p_{1+h}(A)$. The light rows form the family
$\cF=\{F_x:x\notin H\}$, which has VC-dimension at most $d$ and members of
measure at most $\sqrt p$. It is nonempty, for otherwise $p=\E_X\mu(F_X)>\sqrt p$,
which is impossible since $p\le1$. Under $\Prob_{1+h}$ the pair is
$(-h)$-correlated, so \cref{lem:chaining} with $a=\sqrt p$ gives
\[
  p_{1+h}(A)\le\sqrt p+\E_X\Bigl[\max_{F\in\cF}T_{-h}\1_F(X)\Bigr]
  \le\sqrt p+C_1p^{1/8}\le K_0\,p^{1/8}.\qedhere
\]
\end{proof}

\begin{lemma}[One step at noise rate $t$]\label{lem:restriction}
For $0<t\le1$ and $0\le h\le h_d$ we have $p_{(1+h)t}(A)\le K_0\,p_t(A)^{1/8}$.
\end{lemma}

\begin{proof}
Let $I\subseteq[m]$ contain each coordinate independently with probability $t$,
and let $w\in\{-1,1\}^{[m]\setminus I}$ be uniform. Let $A_{I,w}$ be the
submatrix of $A$ whose rows and columns are the points of the subcube
$\{x:x_i=w_i\text{ for all }i\notin I\}$, viewed as a matrix on $Q_I\times Q_I$;
then $\VC(A_{I,w})\le d$. For $s\in[0,2]$, draw $(X',Y')\sim\Prob_s$ on $Q_I$
and let $X,Y$ agree with $X',Y'$ on $I$ and with $w$ elsewhere. The coordinates
of $(X,Y)$ are independent, each $X_i$ is uniform, and
$\Prob[X_i\ne Y_i]=ts/2$, so $(X,Y)\sim\Prob_{ts}$ (note $ts\le2$). Therefore
\[
  p_{ts}(A)=\E_{I,w}\,p_s(A_{I,w}).
\]
We use this with $s=1+h$ and with $s=1$. By \cref{lem:step0} applied to each
$A_{I,w}$ (when $I=\emptyset$ the matrix has a single entry and the inequality is
trivial), and by concavity of $u\mapsto u^{1/8}$,
\[
  p_{(1+h)t}(A)=\E_{I,w}\,p_{1+h}(A_{I,w})\le K_0\,\E_{I,w}\bigl[p_1(A_{I,w})^{1/8}\bigr]
  \le K_0\bigl(\E_{I,w}\,p_1(A_{I,w})\bigr)^{1/8}=K_0\,p_t(A)^{1/8}.\qedhere
\]
\end{proof}

\begin{theorem}\label{thm:noise}
There is an absolute constant $C\ge1$ such that if $\VC(A)\le d$ and
$p_1(A)\ge1/2$, then $p_t(A)\ge\exp\bigl(-C\,t^{-C\sqrt d}\bigr)$ for all
$0<t\le1$.
\end{theorem}

\begin{proof}
Let $\Phi(s)=\log(K/p_s(A))\in[0,\infty]$. If $0<s\le s'\le\min\{1,(1+h_d)s\}$,
then \cref{lem:restriction} gives $\log(1/p_s)\le8\log K_0+8\log(1/p_{s'})$;
adding $\log K=\frac87\log K_0$ to both sides yields
\begin{equation}\label{eq:phi}
  \Phi(s)\le8\,\Phi(s').
\end{equation}
This is~\eqref{eq:step-overview}. Let $L=\lceil\log(1/t)/\log(1+h_d)\rceil$ and
$t_j=\min\{1,t(1+h_d)^j\}$ for $0\le j\le L$. Then $t_0=t$, $t_L=1$ and
$1\le t_{j+1}/t_j\le1+h_d$, so $L$ applications of~\eqref{eq:phi} give
$\log(1/p_t)\le\Phi(t)\le8^L\Phi(1)\le8^L\log(2K)$. Since $\log(1+h)\ge h/2$ for
$h\in(0,1]$, we have $L\le1+4\sqrt d\log(1/t)$ and
$8^L\le8\,t^{-4\log8\,\sqrt d}$. Take $C=\max\{8\log(2K),\,4\log8\}$.
\end{proof}

Note that \cref{thm:noise} does not depend on $m$ and assumes no symmetry of
$A$.

% ===========================================================================
\section{Proof of Theorem~\ref{thm:main}}\label{sec:main}

Let $A$ be a completion of $\GHD^m_r$ and $d=\VC(A)$. We start with three simple
observations.
\begin{enumerate}[label=(\roman*)]
\item $d\ge1$, since column $y$ has a $0$ in row $y$ and a $1$ in row $-y$.
\item We may assume $p_1(A)\ge1/2$. Otherwise we replace $A$ by
  $A'(x,y)=1-A(x,-y)$, which is again a completion of $\GHD^m_r$ (if
  $\dist(x,y)\le r$ then $\dist(x,-y)\ge m-r$, so $A'(x,y)=0$, and symmetrically).
  The matrix $A'$ is obtained from $A$ by permuting columns and complementing
  rows, so $\VC(A')=\VC(A)$, and $p_1(A')=1-p_1(A)$.
\item If $A(x,y)=1$ then $\dist(x,y)>r$. Hence, with $D\sim\Bin(m,t/2)$,
  \begin{equation}\label{eq:presc}
    p_t(A)\le\Prob[D>r].
  \end{equation}
\end{enumerate}

\paragraph{The first bound.}
Take $t=r/m<1/2$. Markov's inequality applied to $2^D$ gives
\[
  \Prob[D>r]\le2^{-r}\,\E\,2^D=2^{-r}\Bigl(1+\frac r{2m}\Bigr)^m
  \le e^{-(\log2-1/2)\,r}.
\]
Combined with~\eqref{eq:presc} and \cref{thm:noise}, this gives
$(\log2-\frac12)\,r\le C(m/r)^{C\sqrt d}$. Multiplying by $m/r$ and using
$1+C\sqrt d\le2C\sqrt d$, we get $(\log2-\frac12)\,m\le C(m/r)^{2C\sqrt d}$, and so
\[
  \log m\le\log\frac{C}{\log2-1/2}+2C\sqrt d\,\log\frac mr\le C_2\sqrt d\,\log\frac mr,
\]
with $C_2=2C+\log\bigl(C/(\log2-\frac12)\bigr)/\log2$, where we used
$\log(m/r)\ge\log2$ and $d\ge1$. This proves the first part of \cref{thm:main}
with $c=C_2^{-2}$.

\paragraph{Thresholds close to $m/2$.}
When $r$ is close to $m/2$, the choice $t=r/m$ is wasteful: it only brings the
expected distance down to about $m/4$. Stopping just below the threshold gives
the following general bound.

\begin{theorem}\label{thm:general}
There is an absolute constant $c_0>0$ such that for all integers $1\le r<m/2$,
with $\lambda=\log\frac m{2r}>0$, every completion $A$ of $\GHD^m_r$ satisfies
\[
  \VC(A)\ \ge\ c_0\left(\frac{\log(1+\lambda\sqrt m)}{\lambda}\right)^{2}.
\]
\end{theorem}

\begin{proof}
As before, $d\ge1$ and we may assume $p_1(A)\ge1/2$. Let $s=1/\sqrt d$ and
$t=\frac{2r}{m}e^{-s}=e^{-\lambda-s}\in(0,1)$, so that $\E D=re^{-s}$. Markov's
inequality applied to $e^{sD}$ and $1+x\le e^x$ give
\[
  \Prob[D>r]\le e^{-sr}\Bigl(1+\frac t2(e^s-1)\Bigr)^m
  \le\exp\Bigl(-sr+\frac{mt}2(e^s-1)\Bigr)=\exp\bigl(-r(s-1+e^{-s})\bigr)
  \le e^{-rs^2/4},
\]
where the last step uses
$s-1+e^{-s}=\int_0^s(1-e^{-u})\,du\ge\int_0^s\frac u2\,du$, valid since
$1-e^{-u}\ge u/(1+u)\ge u/2$ for $u\in[0,1]$. By~\eqref{eq:presc} and
\cref{thm:noise},
\[
  \frac{r}{4d}=\frac{rs^2}{4}\le C\,t^{-C\sqrt d}=Ce^{C}\,e^{C\lambda\sqrt d}.
\]
Since $m=2re^{\lambda}$ and $\lambda\le\lambda\sqrt d$, we get
$m\le C_3\,d\,e^{C_3\lambda\sqrt d}$ with $C_3=8Ce^C$. Let $u=\lambda\sqrt d$.
Taking square roots and multiplying by $\lambda$ gives
$\lambda\sqrt m\le\sqrt{C_3}\,u\,e^{C_3u/2}$, so
\[
  1+\lambda\sqrt m\le\bigl(1+\sqrt{C_3}\,u\bigr)e^{C_3u/2}\le e^{C_4u},
  \qquad C_4=\sqrt{C_3}+C_3/2.
\]
Hence $\log(1+\lambda\sqrt m)\le C_4\lambda\sqrt d$, which is the claim with
$c_0=C_4^{-2}$.
\end{proof}

\begin{proof}[Proof of the second part of \cref{thm:main}]
Assume $m-2r\le B\sqrt m$. If $m<4B^2$ then $\VC(A)\ge1>m/(4B^2)$. Otherwise
$v=(m-2r)/m\le B/\sqrt m\le1/2$, so $\lambda=-\log(1-v)\le2v$ and
$z=\lambda\sqrt m\le2B$. Since $\log(1+z)\ge z/(1+z)$,
\[
  \frac{\log(1+\lambda\sqrt m)}{\lambda}=\sqrt m\,\frac{\log(1+z)}{z}
  \ge\frac{\sqrt m}{1+2B},
\]
and \cref{thm:general} gives $\VC(A)\ge c_0m/(1+2B)^2$. We can take
$c_B=\min\{c_0/(1+2B)^2,\,1/(4B^2)\}$.
\end{proof}

% ===========================================================================
\section{Littlestone dimension one and halfspaces}\label{sec:LD}

\begin{proof}[Proof of \cref{prop:LD}]
Let $x,x'$ be two rows that are both specified in column $y$. If they agree
there, both are within distance $r$ of the same point ($y$ or $-y$), so
$\dist(x,x')\le2r$. If they disagree, they are within distance $r$ of $y$ and
$-y$ respectively, so $\dist(x,x')\ge m-2r>2r$. Hence two rows that agree on one
column where both are specified cannot disagree on another such column. In
particular no pair of columns is shattered (the rows realizing $00$ and $01$
would contradict this), so $\VC\le1$. For the same reason, in a decision tree of
depth two, the rows following the two paths below a child of the root agree on
the root's column and cannot give opposite answers at that child, so
$\LD\le1$. Finally, column $y$ has both values, in rows $y$ and $-y$.
\end{proof}

\begin{proof}[Proof of \cref{cor:LD}]
Let $m=\lfloor\log_2N\rfloor\ge10$ and $r=\lfloor m/10\rfloor\ge1$, so that
$4r<m$, and add $N-2^m$ columns of stars to $\GHD^m_r$. No row follows an edge
below a node labelled by a column of stars, so the Littlestone dimension is still
one by \cref{prop:LD}. Every completion contains a completion of $\GHD^m_r$, so
by \cref{thm:main} its VC-dimension is at least $c(\log m/\log(m/r))^2$. Finally
$m/r<20$, and $m\ge\frac12\log_2N\ge\sqrt{\log N}$ gives
$\log m\ge\frac12\log\log N$, so $c'=c/(4\log^220)$ works.
\end{proof}

\begin{proof}[Proof of \cref{thm:sphere}]
Suppose that $v_1,\dots,v_k\in\sph^{m-1}$ are shattered by $M^m_\gamma$. Then for
every $\sigma\in\{-1,1\}^k$ there is a unit vector $u$ with
$\sigma_i\langle u,v_i\rangle\ge\gamma$ for all $i$, and so
$\|\sum_i\sigma_iv_i\|\ge\langle u,\sum_i\sigma_iv_i\rangle\ge k\gamma$. For
uniformly random signs, $\E\|\sum_i\sigma_iv_i\|^2=\sum_i\|v_i\|^2=k$. Hence
$k^2\gamma^2\le k$, that is, $k\le\gamma^{-2}$.

For the lower bound, note that
$\langle x/\sqrt m,\,y/\sqrt m\rangle=1-2\dist(x,y)/m$ for $x,y\in Q_m$. Let
$r=\lfloor(1-\gamma)m/2\rfloor$. As distances are integers, this inner product is
at least $\gamma$ if and only if $\dist(x,y)\le r$, and at most $-\gamma$ if and
only if $\dist(x,y)\ge m-r$. Thus the restriction of $M^m_\gamma$ to the scaled
cube $Q_m/\sqrt m$ is exactly $\GHD^m_r$, and the restriction of a completion is a
completion of $\GHD^m_r$. Since $m\ge4/(1-\gamma)$, we have
$(1-\gamma)m/2\ge2$, so $r\ge(1-\gamma)m/4\ge1$ and $m/r\le4/(1-\gamma)$; also
$r<m/2$. \Cref{thm:main} gives the bound.
\end{proof}

\begin{proof}[Proof of \cref{cor:ramsey}]
Let $\ell=\lceil\log_2k\rceil$, so $k+\ell\le2k$, and let
$C_\gamma=\max\{1,\sqrt{2/c}\}\log\frac{4}{1-\gamma}$. If $m\ge\exp(C_\gamma\sqrt k)$,
then $m\ge4/(1-\gamma)$ and \cref{thm:sphere} provides at least $2k\ge k+\ell$
shattered columns; fix $k+\ell$ of them. Given a binary $k\times k$ matrix,
append to its $i$-th row the $\ell$-bit binary expansion of $i-1$. The resulting
$k$ words are distinct, so shattering provides $k$ distinct rows realizing them,
and the first $k$ columns give the desired submatrix.
\end{proof}

% ===========================================================================
\section{Open problems}\label{sec:open}

Our bound is constant when $r\le m^{1-\eps}$: the iteration of
\cref{sec:noise} needs about $\sqrt d\log(m/r)$ steps, each of which may multiply
$\log(1/p_t)$ by a constant, and the resulting bound $(m/r)^{O(\sqrt d)}$ on
$\log(1/p_{r/m})$ already exceeds $r$ when $d$ is a large enough constant
(depending on $\eps$).
\Cref{rem:sharp} shows that the step size cannot be increased for this method.

\begin{question}[{\cite[Conjecture~39]{FHV}}]
Does the minimum VC-dimension of a completion of $\GHD^m_r$ tend to infinity
with $r$, uniformly in $m$? For instance, when $r=\lfloor m^{1/3}\rfloor$?
\end{question}

\begin{question}
For fixed $\alpha\in(0,1/2)$, what is the order of magnitude of the minimum
VC-dimension of a completion of $\GHD^m_{\lfloor\alpha m\rfloor}$? It lies between
$\Omega((\log m)^2)$ and $O(m)$.
\end{question}

% ===========================================================================

\end{document}